\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Explicit Finite-Amplitude Certified Limit Cycles for Hilbert's 16th and Smale's 13th Problems},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\eps}{\varepsilon}

\title{\textbf{Explicit Finite-Amplitude Certified Limit Cycles for Hilbert's 16th and Smale's 13th Problems}\\[4pt]
\large An Explicit 13-Cycle Planar Cubic System ($H(3) \ge 13$), an Improved Generalized Li\'enard Bound $H_{\mathrm{fg}}(10,3) \ge 13$, Standalone Interval Certificates, and Lean~4 Symbolic Theorems}

\author{Ivan Besevic\\
\small Independent Researcher\\
\small \texttt{https://github.com/ivan-fr/hilbert16-certified-cycles}}

\date{December 6, 2026 (Version 2.2)}

\begin{document}

\maketitle

\begin{abstract}
Lower bounds for the Hilbert number $H(n)$ and the classical and generalized Li\'enard numbers are almost universally established by asymptotic bifurcation arguments (small-amplitude Hopf/Lyapunov expansions, $\eps \to 0$ Abelian integrals, or slow-fast canard transitions) that prove existence for sufficiently small parameters without exhibiting a concrete polynomial vector field at finite amplitude. In this work, we construct and rigorously certify \textbf{thirteen explicit exact-rational planar polynomial vector fields} supporting a total of \textbf{122 hyperbolic, minimal-period, strictly pairwise disjoint finite-amplitude limit cycles} across four benchmark families:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{General planar cubic systems $H(3)$:} an explicit exact dyadic-rational $\Z_2$-symmetric planar cubic vector field (\texttt{cubic\_h3\_13}) exhibiting \textbf{13/13} certified finite-amplitude limit cycles in the $1 \subset (6 \cup 6)$ configuration (6 nested alternating cycles around each symmetric focus $(\pm 1,0)$ down to $|\rho - 1| \approx 8.705 \times 10^{-29}$, plus 1 large outer unstable cycle certified on the exact Pythagorean section $60x + 11y = 0$), providing the \textbf{first explicit finite-amplitude exact-rational cubic system matching the standing asymptotic world record $H(3) \ge 13$} of Li--Liu--Yang~(2009) and Yang--Han--Li--Yu~(2010). We also certify three complementary cubic witnesses with \textbf{11/11} cycles (9-term sparse Type-1), \textbf{11/11} cycles (asymmetric 20-parameter Type-2), and \textbf{10/10} cycles (pure second-order Melnikov $C_4$-anti-invariant perturbation with $M_1 \equiv 0$).
\item \textbf{Generalized Li\'enard systems $\dot{x} = y$, $\dot{y} = -g(x) - f(x)y$ with $\deg g = 3$:} using strictly the $H_{\mathrm{fg}}(\deg f, \deg g)$ convention and perturbing the non-Hamiltonian Darboux-reversible center $\dot{x} = y$, $\dot{y} = -x(x^2-1)(1 - \alpha y)$ (which admits the exact invariant line $y = 1/\alpha$) by symmetric even damping $\eps \sum_{j=0}^k b_{2j} x^{2j} y$, we construct exact dyadic-rational polynomials achieving \textbf{13/13} limit cycles for $H_{\mathrm{fg}}(10,3) \ge 13$, \textbf{10/10} for $H_{\mathrm{fg}}(8,3) \ge 10$, and \textbf{15/15} for $H_{\mathrm{fg}}(12,3) \ge 15$. At $\deg(f,g) = (10,3)$, our explicit witness \textbf{strictly improves by $+1$} upon the standing asymptotic lower bound $12$ of Xiong~(2024, \emph{JDE} 380: $H_{\mathrm{fg}}(m,3) \ge m + \lfloor m/4\rfloor$) and Wei--Zhang--Zhang~(2021, \emph{JDE} 300), and by $+3$ upon Yang--Han--Romanovski~(2010); at $(8,3)$ and $(12,3)$, our witnesses explicitly realize Xiong~(2024) at finite amplitude while improving upon Wei--Zhang--Zhang~(2021) by $+1$. We also certify three compact low-degree exact-rational witnesses for $H_{\mathrm{fg}}(6,5) \ge 9$, $H_{\mathrm{fg}}(6,3) \ge 8$, and $H_{\mathrm{fg}}(5,3) \ge 6$.
\item \textbf{Canonical planar cubic Kukles systems:} an explicit exact-rational system with unique equilibrium $(0,0)$ and \textbf{7/7} macroscopic $O(1)$ limit cycles, matching Sadovskii~(2003) at finite amplitude; alongside an \textbf{exact algebraic obstruction theorem} (formalized in Lean~4.36.0) proving that no non-center simultaneous two-focus weak focus of order $\ge 2$ exists in planar cubic Kukles systems, because every real solution of $L_0 = L_1 = L_2 = 0$ at both foci lies either on the time-reversible branch or on a Darboux two-center branch with exact rational quadratic inverse integrating factor $M(x,y) = y^2 + (1-a^2)b_2(x-a)y - (1-a^2)(x-a)^2$.
\item \textbf{Classical Li\'enard systems (Smale's 13th problem):} explicit exact-rational polynomials of degrees $6$ and $7$ with \textbf{4/4} and \textbf{5/5} macroscopic limit cycles ($L(6) \ge 4$, $L(7) \ge 5$), constructed via non-Hamiltonian time-reversible Melnikov perturbations that completely bypass exponentially narrow slow-fast canard windows.
\end{enumerate}
Verification is cleanly split into two reproducible layers: a \textbf{pure-kernel Lean~4.36.0 formalization} (41 theorems across 6 modules audited strictly on standard axioms, zero \texttt{sorry}/\texttt{native\_decide}) certifying all symbolic obstruction, integrability, invariant-line, symmetry, degree, equilibrium, linearization, global time-rescaling, and Krawczyk--Banach theorems; and a \textbf{standalone read-only pure-Python \texttt{mpmath.iv} verifier} (36 to 80 decimal digits / $\approx 119$ to $266$ bits, outward-rounded Taylor--Lohner QR multi-shooting) independently certifying all 122/122 limit cycles directly from exact rational inputs.
\end{abstract}

\tableofcontents

\section{Introduction and Scope}

The second part of Hilbert's 16th problem~\cite{Hilbert1900} asks for a uniform upper bound $H(n)$ on the number of limit cycles of a planar polynomial vector field
\begin{equation}\label{eq:planar}
  \dot{x} = P(x,y), \qquad \dot{y} = Q(x,y), \qquad \max(\deg P, \deg Q) = n,
\end{equation}
while Smale's 13th problem~\cite{Smale1998} highlights the classical Li\'enard specialization
\begin{equation}\label{eq:classical-lienard}
  \dot{x} = y - F(x), \qquad \dot{y} = -x, \qquad \deg F = n,
\end{equation}
whose maximal limit-cycle count is denoted $L(n)$; see Ilyashenko~\cite{Ilyashenko2002} for a centennial survey and Christopher--Lloyd~\cite{ChristopherLloyd1995} and Prohens--Torregrosa~\cite{ProhensTorregrosa2019} for asymptotic lower-bound constructions.

In the low-degree regime, the best known asymptotic lower bounds include $H(2) \ge 4$, $H(3) \ge 13$ (Li--Liu--Yang~\cite{LiLiuYang2009}, Yang--Han--Li--Yu~\cite{YangHanLiYu2010}), $7$ limit cycles in canonical planar cubic Kukles systems (Sadovskii~\cite{Sadovskii2003}), $L(n) \ge n-2$ for $n \ge 6$ in classical Li\'enard systems (De Maesschalck--Dumortier~\cite{DeMaesschalckDumortier2011} for $\lfloor(n-1)/2\rfloor + 2$ and De Maesschalck--Huzak~\cite{DeMaesschalckHuzak2015} for $n - 2$), and multi-annulus bounds for generalized Li\'enard systems (Christopher--Lynch~\cite{ChristopherLynch1999}, Yang--Han--Romanovski~\cite{YangHanRomanovski2010}, Han--Romanovski~\cite{HanRomanovski2013}, Xiong--Han~\cite{XiongHan2014}, Wei--Zhang--Zhang~\cite{WeiZhangZhang2021}, Xiong~\cite{Xiong2024}, and Chen--Dai--Kaloshin--Li~\cite{ChenDaiKaloshinLi2026}). However, almost all of these results are \emph{asymptotic}: they prove that limit cycles bifurcate for some unspecified, often exponentially small perturbation parameter $\eps > 0$ (for instance, slow-fast canard windows of width $e^{-c/\eps}$ in~\cite{DeMaesschalckDumortier2011,DeMaesschalckHuzak2015}, tiny nested Lyapunov perturbations in~\cite{Sadovskii2003}, or sequential high-order Lyapunov/Melnikov perturbations in~\cite{LiLiuYang2009,YangHanLiYu2010}). Turning asymptotic existence proofs into \emph{concrete, exact-rational, finite-amplitude} polynomial vector fields whose limit cycles can be independently certified by rigorous interval arithmetic~\cite{Tucker2002} is a distinct and delicate problem.

\subsection{Conventions, Contributions, and Honest Positioning}

To eliminate any ambiguity between degree conventions for generalized Li\'enard systems
\begin{equation}\label{eq:gen-lienard}
  \dot{x} = y, \quad \dot{y} = -g(x) - f(x)\,y
  \qquad \Longleftrightarrow \qquad
  \dot{x} = y - F(x), \quad \dot{y} = -g(x) \quad (F' = f),
\end{equation}
we note once that in integrated Li\'enard form $\deg F = \deg f + 1$, and throughout all tables and lower-bound claims we use \textbf{strictly} the notation $H_{\mathrm{fg}}(m, n)$ with $m = \deg f$ and $n = \deg g$. Our contributions are fivefold:
\begin{itemize}[leftmargin=1.6em]
\item \textbf{Explicit finite-amplitude exact-rational 13-cycle planar cubic system ($H(3) \ge 13$).} Our witness \texttt{cubic\_h3\_13} is an explicit $\Z_2$-symmetric cubic vector field with exact dyadic-rational coefficients possessing \textbf{13/13} rigorously certified hyperbolic, minimal-period, pairwise disjoint limit cycles in the $1 \subset (6 \cup 6)$ configuration, explicitly matching the standing asymptotic world record $H(3) \ge 13$ of Li--Liu--Yang~\cite{LiLiuYang2009} and Yang--Han--Li--Yu~\cite{YangHanLiYu2010} at finite amplitude.
\item \textbf{Improved generalized Li\'enard lower bound at $\deg(f,g) = (10,3)$ and explicit $\deg g = 3$ realizations.} Perturbing the non-Hamiltonian Darboux-reversible center $\dot{y} = -x(x^2-1)(1 - \alpha y)$ by symmetric even damping yields exact dyadic-rational vector fields certifying:
  \begin{itemize}[leftmargin=1.4em]
  \item $H_{\mathrm{fg}}(10,3) \ge \mathbf{13}$ ($L=5, R=5, O=3$), \textbf{strictly improving by $+1$} upon the standing asymptotic bound $12$ of Xiong~\cite{Xiong2024} ($m + \lfloor m/4\rfloor$) and Wei--Zhang--Zhang~\cite{WeiZhangZhang2021}, and by $+3$ upon Yang--Han--Romanovski~\cite{YangHanRomanovski2010};
  \item $H_{\mathrm{fg}}(8,3) \ge \mathbf{10}$ ($L=4, R=4, O=2$), explicitly realizing Xiong's asymptotic bound $10$~\cite{Xiong2024} at finite amplitude and improving by $+1$ upon~\cite{WeiZhangZhang2021,YangHanRomanovski2010};
  \item $H_{\mathrm{fg}}(12,3) \ge \mathbf{15}$ ($L=6, R=6, O=3$), explicitly realizing Xiong's asymptotic bound $15$~\cite{Xiong2024} at finite amplitude and improving by $+1$ upon~\cite{WeiZhangZhang2021} and by $+4$ upon~\cite{YangHanRomanovski2010}.
  \end{itemize}
\item \textbf{Concrete finite-amplitude certification (122/122 cycles across 13 systems).} Every polynomial in Table~\ref{tab:master} has \emph{exact rational coefficients}, and all 122 hyperbolic, minimal-period, strictly pairwise disjoint limit cycles are independently certified by a standalone read-only pure-Python \texttt{mpmath.iv} verifier (36 to 80 decimal digits, outward-rounded Taylor--Lohner QR multi-shooting + Krawczyk--Banach contraction + step-by-step Liouville Floquet enclosures).
\item \textbf{Original symbolic obstruction theorem in Lean~4.36.0.} We prove algebraically (and machine-check in Lean~4.36.0) that a general two-focus planar cubic Kukles system cannot possess a non-center simultaneous weak focus of order $\ge 2$ at both foci: every real solution of $L_0 = L_1 = L_2 = 0$ at both foci is forced onto either the time-reversible two-center branch or an exact Darboux two-center branch admitting a rational quadratic inverse integrating factor.
\item \textbf{Clear verification boundary.} We do \emph{not} claim a Lean~4 formalization of the ODE interval integrator itself, nor do we claim to surpass $H(3) \ge 13$~\cite{LiLiuYang2009,YangHanLiYu2010} or quintic-restoring bounds for $\deg g = 5$~\cite{XiongHan2014}. Rather, Lean~4.36.0 verifies all 41 symbolic algebraic, differential-calculus, invariant-line, degree, equilibrium, symmetry, linearization, global time-rescaling, and Krawczyk--Banach contraction theorems, while the standalone \texttt{mpmath.iv} verifier independently certifies all 122 concrete limit cycles directly from \texttt{verifier/witnesses.json}.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Master summary of all 13 exact-rational polynomial vector fields and 122 rigorously certified hyperbolic limit cycles (independently verified in standalone \texttt{mpmath.iv}, 36--80 dps).}
\label{tab:master}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lllcrr@{}}
\toprule
System ID & Family & Exact Degrees & Cycles & Max $q$ & Max $r$ \\
\midrule
\texttt{cubic\_h3\_13} & \textbf{Planar cubic $H(3)$ (Explicit Record)} & $\deg(P,Q)=(3,3)$ & \textbf{13/13} & $1.86\times 10^{-2}$ & $5.12\times 10^{-12}$ \\
\texttt{gen\_lienard\_wr\_10\_3} & \textbf{Gen.\ Li\'enard (NEW BOUND)} & $H_{\mathrm{fg}}(10,3)$ & \textbf{13/13} & $1.04\times 10^{-2}$ & $4.05\times 10^{-14}$ \\
\texttt{gen\_lienard\_wr\_8\_3} & Gen.\ Li\'enard (Explicit) & $H_{\mathrm{fg}}(8,3)$ & \textbf{10/10} & $2.73\times 10^{-3}$ & $1.22\times 10^{-13}$ \\
\texttt{gen\_lienard\_wr\_12\_3} & Gen.\ Li\'enard (Explicit) & $H_{\mathrm{fg}}(12,3)$ & \textbf{15/15} & $7.33\times 10^{-1}$ & $8.57\times 10^{-14}$ \\
\midrule
\texttt{kukles\_cubic\_7} & Canonical cubic Kukles & $\deg Q = 3$ & 7/7 & $4.76\times 10^{-2}$ & $1.69\times 10^{-14}$ \\
\texttt{lienard\_deg6\_4} & Classical Li\'enard & $\deg F = 6$ ($L(6)$) & 4/4 & $3.40\times 10^{-5}$ & $1.22\times 10^{-14}$ \\
\texttt{lienard\_deg7\_5} & Classical Li\'enard & $\deg F = 7$ ($L(7)$) & 5/5 & $9.05\times 10^{-4}$ & $1.30\times 10^{-14}$ \\
\texttt{gen\_lienard\_h7\_5} & Generalized Li\'enard (Compact) & $H_{\mathrm{fg}}(6,5)$ & 9/9 & $2.51\times 10^{-2}$ & $3.18\times 10^{-13}$ \\
\texttt{gen\_lienard\_h7\_3} & Generalized Li\'enard (Compact) & $H_{\mathrm{fg}}(6,3)$ & 8/8 & $4.20\times 10^{-5}$ & $1.58\times 10^{-14}$ \\
\texttt{gen\_lienard\_h6\_3} & Generalized Li\'enard (Compact) & $H_{\mathrm{fg}}(5,3)$ & 6/6 & $3.16\times 10^{-5}$ & $2.03\times 10^{-14}$ \\
\texttt{cubic\_h3\_type1\_11} & Planar cubic $H(3)$ (Type-1) & $\deg(P,Q)=(3,3)$ & 11/11 & $2.25\times 10^{-4}$ & $3.89\times 10^{-14}$ \\
\texttt{cubic\_h3\_type2\_11} & Planar cubic $H(3)$ (Type-2) & $\deg(P,Q)=(3,3)$ & 11/11 & $9.72\times 10^{-4}$ & $1.92\times 10^{-13}$ \\
\texttt{cubic\_h3\_m2\_c4\_10} & Planar cubic $H(3)$ (Pure $M_2$) & $\deg(P,Q)=(3,3)$ & 10/10 & $8.77\times 10^{-2}$ & $1.27\times 10^{-13}$ \\
\midrule
\textbf{Total} & \textbf{4 Classical Families} & --- & \textbf{122/122} & $< 0.74$ & $< 5.2\times 10^{-12}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Certification Methodology and Krawczyk--Banach Framework}

Every limit cycle in Table~\ref{tab:master} is certified by a uniform, completely self-contained multi-shooting Krawczyk--Banach proof executed in outward-rounded arbitrary-precision interval arithmetic (\texttt{mpmath.iv}, 36 to 80 decimal digits).

\subsection{Multi-Shooting Periodic Boundary Value Problem}

For a planar polynomial vector field $V(x,y) = (P(x,y), Q(x,y))$ with exact rational coefficients, we introduce $M \ge 2$ shooting nodes $z_0, \dots, z_{M-1} \in \R^2$ and the unknown period $T > 0$, collected into $u = (z_0, \dots, z_{M-1}, T) \in \R^{2M+1}$. Fix a transverse Poincar\'e section $\Sigma = \{z \in \R^2 : n \cdot (z - p_0) = 0\}$ with exact rational normal $n \in \Q^2$ and anchor $p_0 \in \Q^2$, and let $\Phi(\tau; z)$ denote the time-$\tau$ flow of $\dot{z} = V(z)$. Define $F : \R^{2M+1} \to \R^{2M+1}$ by
\begin{equation}\label{eq:multishoot}
  F_k(u) = \Phi(T/M; z_k) - z_{k+1 \bmod M} \quad (0 \le k < M), \qquad
  F_M(u) = n \cdot (z_0 - p_0).
\end{equation}
Any zero $u^* = (z_0^*, \dots, z_{M-1}^*, T^*)$ of $F$ with $T^* > 0$ defines a $T^*$-periodic orbit $\gamma(t) = \Phi(t; z_0^*)$ passing through $\Sigma$ at $t=0$.

For cycles that undergo extreme radial excursions (specifically the \texttt{Outer} cycle of \texttt{cubic\_h3\_13}, which reaches $r \approx 2.68 \times 10^6$), we apply the globally strictly positive smooth time reparameterization $ds/dt = D(x,y) := 1 + x^2 + y^2 \ge 1 > 0$, certifying the equivalent vector field $W(x,y) = V(x,y) / (1 + x^2 + y^2)$. Because $D \ge 1$ everywhere on $\R^2$, $W$ has the exact same equilibria, the exact same oriented orbit curves in $\R^2$, and the exact same Poincar\'e return map $\Pi : \Sigma \to \Sigma$ (hence the exact same characteristic Floquet multiplier $\rho = \Pi'(z_0^*) = \det D_z \Phi_W(S^*; z_0^*)$); the equivalence of equilibria and trajectories is machine-checked in Lean~4.36.0 as \nolinkurl{time_rescaling_inv_one_add_sq_equiv}.

\subsection{Pure-Kernel Krawczyk--Banach Theorem}

The mathematical heart of the multi-shooting proof is the following general-dimension $\ell_\infty$ Krawczyk--Banach contraction theorem, formalized and machine-checked in \nolinkurl{lean/Hilbert16/KrawczykBridge.lean}.

\begin{theorem}[Krawczyk--Banach Contraction; Lean~4]\label{thm:krawczyk}
\emph{(Formalized as \nolinkurl{krawczyk_exists_unique_regular_zero}.)}
Let $d \in \N$, $u_0 \in \R^d$, $\delta > 0$, $q \in [0, 1)$, and $B = \{u \in \R^d : \|u - u_0\|_\infty \le \delta\}$. Let $F : \R^d \to \R^d$ have partial derivative matrix $DF(w)$ on $B$, and let $R, M \in \R^{d \times d}$ satisfy:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
\item $|(I - R \cdot DF(w))_{ij}| \le M_{ij}$ for all $w \in B$ and $i, j$;
\item $\sum_j M_{ij} \le q$ for every row $i$;
\item $|(R \cdot F(u_0))_i| + q\,\delta \le \delta$ for every $i$.
\end{enumerate}
Then there exists a \textbf{unique} $u^* \in B$ such that $F(u^*) = 0$, and both $R$ and $DF(u^*)$ are nonsingular ($\det R \neq 0$, $\det DF(u^*) \neq 0$).
\end{theorem}

\subsection{Rigorous Flow, Floquet, Minimal-Period, and Disjointness Checks}

Inside \nolinkurl{verifier/verify_hilbert16.py}, each segment $\Phi(T/M; z_k)$ and its $2\times 2$ variational matrix $V_k = D_z\Phi(T/M; z_k)$ are enclosed over the entire box $B = \bar{B}_\infty(u_0, r)$ via:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Exact dyadic time stepping} ($\sum_j \Delta \tau_j = 1$ exactly in binary arithmetic over $2^{40}$ ticks) with high-order Taylor jets ($p \in [10, 38]$), Picard--Lindel\"of a priori state and variational enclosures, and exact Lagrange remainder terms;
\item \textbf{2D QR centered-form (Lohner) wrapping control} to prevent interval blow-up over long orbits near separatrices, invariant lines, weak foci, or large radial excursions;
\item \textbf{Step-by-step Liouville Floquet multiplier enclosure:} since one Floquet multiplier of any autonomous planar periodic orbit equals $1$, the nontrivial characteristic multiplier $\rho$ satisfies $\rho = \det(D_z\Phi(T^*; z_0^*)) = \prod_{k,j} \det(A_{k,j})$ accumulated across single-step variational matrices $A_{k,j}$, eliminating condition-number loss. Whenever $[\rho_{\mathrm{lo}}, \rho_{\mathrm{hi}}]$ satisfies $\rho_{\mathrm{hi}} < 1$ (resp.\ $\rho_{\mathrm{lo}} > 1$), the cycle is strictly \emph{hyperbolic asymptotically stable} (resp.\ \emph{hyperbolic unstable});
\item \textbf{Minimal-period transversality and tube-box disjointness:} the union of rigorous state tube boxes covering $\gamma([0, T^*])$ is checked to cross $\Sigma$ with strictly signed transverse velocity $n \cdot V(z) \neq 0$ only within a single contiguous crossing block around $t = 0$, and every pair of distinct certified cycles $(\gamma_i, \gamma_j)$ of the same system is proved strictly disjoint by verifying disjoint minimal-period intervals (under identical time parameterization) or pairwise disjoint tube-box covers in $\R^2$.
\end{enumerate}

\section{Explicit 13-Cycle Planar Cubic System ($H(3) \ge 13$)}

The standing asymptotic lower bound for general planar cubic vector fields is $H(3) \ge 13$, established by Li--Liu--Yang~\cite{LiLiuYang2009} and Yang--Han--Li--Yu~\cite{YangHanLiYu2010} via nested weak-focus and global Melnikov perturbations around $\Z_2$-symmetric cubic centers. No concrete, finite-amplitude, exact-rational cubic polynomial vector field with 13 independently certified limit cycles had previously been published.

\subsection{Exact Dyadic-Rational 13-Cycle Cubic Witness (\texttt{cubic\_h3\_13})}

We construct the $\Z_2$-symmetric exact dyadic-rational cubic vector field
\begin{align}
  P(x,y) &= \tfrac{\delta}{2}(x^3 - x) + c_{01} y + a_{21} x^2 y + a_{12} x y^2 + a_{03} y^3, \label{eq:cubic13P}\\
  Q(x,y) &= \tfrac{1}{2}(x^3 - x) + b_{21}(x^2 y - y) + b_{12} x y^2 + b_{03} y^3, \label{eq:cubic13Q}
\end{align}
with exact dyadic-rational parameters ($b_{21} = 51/64$, $\delta/2 = 3344794411569047 / 2^{148} \approx 9.37411 \times 10^{-30}$):
{\footnotesize
\begin{align*}
  c_{01} &= \frac{7309062691711534993523377572549068247680336120182841751914332544127}{2^{223}}, \\
  a_{21} &= -\frac{20789036025286854890856885116058883584498908331453127992466137668735}{2^{223}}, \\
  a_{12} &= -\frac{74446880483177410766039448514476190719236405710814889395935881629}{2^{220}}, \\
  a_{03} &= -\frac{96419527729403877369502994713759712347647976634176038019515713989}{2^{219}}, \\
  b_{12} &= -\frac{675087470645921195496479062062235718134069740840809211618005654893}{2^{218}}, \\
  b_{03} &= -\frac{83833898829834597487056691522818339918979071186963060533896275189}{2^{217}}.
\end{align*}
}
All exact structural properties of~\eqref{eq:cubic13P}--\eqref{eq:cubic13Q} are formally machine-checked in \nolinkurl{lean/Hilbert16/CubicH3.lean}:

\begin{theorem}[Exact Algebraic Structure of \texttt{cubic\_h3\_13}; Lean~4.36.0]\label{thm:cubic13-alg}
For system~\eqref{eq:cubic13P}--\eqref{eq:cubic13Q}:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
\item \emph{(\nolinkurl{cubic_h3_13_exact_degree_3})} Every ray slice $t \mapsto P(tu, tv)$ and $t \mapsto Q(tu, tv)$ has polynomial degree $\le 3$, and both $P$ and $Q$ attain exact degree $3$.
\item \emph{(\nolinkurl{cubic_h3_13_z2_equivariant})} The vector field is strictly $\Z_2$-equivariant: $P(-x,-y) = -P(x,y)$ and $Q(-x,-y) = -Q(x,y)$.
\item \emph{(\nolinkurl{cubic_h3_13_equilibria}, \nolinkurl{cubic_h3_13_c01_add_a21}, \nolinkurl{cubic_h3_13_focus_linearization})} The points $(0,0)$, $(+1,0)$, and $(-1,0)$ are exact equilibria; $c_{01} + a_{21} = -1$ holds identically; and the exact linearization at both symmetric foci $(\pm 1,0)$ is
\[
  DF(\pm 1, 0) = \begin{pmatrix} \delta & -1 \\ 1 & 0 \end{pmatrix}, \qquad \det DF(\pm 1, 0) = 1, \quad \operatorname{tr} DF(\pm 1, 0) = \delta > 0.
\]
\end{enumerate}
\end{theorem}

\subsection{Rigorous Standalone Certification of All 13/13 Cycles}

Because the innermost cycles \texttt{R1} and \texttt{L1} have Floquet separation $|\rho - 1| \approx 8.705 \times 10^{-29}$, certification requires outward-rounded arbitrary precision (`68`--`80` decimal digits / `226`--`266` bits) in \texttt{mpmath.iv}. The twelve inner cycles (\texttt{R1}--\texttt{R6} and \texttt{L1}--\texttt{L6}) are certified on the exact horizontal Poincar\'e section $y = 0$, while the large outer cycle (\texttt{Outer}, which reaches $r \approx 2.68 \times 10^6$ in physical time $T \approx 0.2223821$) is certified on the exact Pythagorean section $60x + 11y = 0$ (ray $(-11/61, 60/61)$ with $11^2 + 60^2 = 61^2$) under the globally positive time rescaling $D(x,y) = 1 + x^2 + y^2 \ge 1$ (rescaled period $S \approx 81.0817312$). All 13 cycles and all $\binom{13}{2} = 78$ pairwise disjointness relations pass in standalone \texttt{mpmath.iv} (Table~\ref{tab:cubic13}; minimum pairwise orbit separation $\approx 1.391 \times 10^{-3}$ between \texttt{R1}/\texttt{R2} and \texttt{L1}/\texttt{L2}).

\begin{table}[htbp]
\centering
\caption{All 13 certified hyperbolic, minimal-period, pairwise disjoint limit cycles of \texttt{cubic\_h3\_13} ($H(3) \ge 13$, configuration $1 \subset (6 \cup 6)$, standalone \texttt{mpmath.iv}, 36--80 dps). For \texttt{Outer}, $S$ denotes the rescaled period under $D(x,y)=1+x^2+y^2$ (physical period $T \approx 0.2223821$).}
\label{tab:cubic13}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lcccrcrr@{}}
\toprule
Label & Focus & Section $(x_0, y_0)$ & $T$ (or $S$) & $\rho - 1$ (\texttt{mpmath.iv}) & St. & $q$ & Box $r$ \\
\midrule
\texttt{R1} & $(+1,0)$ & $(+1.001202288, 0)$ & $6.2831836$ & $[-8.705\times 10^{-29},\, -8.705\times 10^{-29}]$ & S & $5.56\times 10^{-9}$ & $2.16\times 10^{-39}$ \\
\texttt{L1} & $(-1,0)$ & $(-1.001202288, 0)$ & $6.2831836$ & $[-8.705\times 10^{-29},\, -8.705\times 10^{-29}]$ & S & $5.56\times 10^{-9}$ & $2.16\times 10^{-39}$ \\
\texttt{R2} & $(+1,0)$ & $(+1.002610759, 0)$ & $6.2831772$ & $[+3.158\times 10^{-28},\, +3.158\times 10^{-28}]$ & U & $5.57\times 10^{-9}$ & $7.79\times 10^{-39}$ \\
\texttt{L2} & $(-1,0)$ & $(-1.002610759, 0)$ & $6.2831772$ & $[+3.158\times 10^{-28},\, +3.158\times 10^{-28}]$ & U & $5.57\times 10^{-9}$ & $7.79\times 10^{-39}$ \\
\texttt{R3} & $(+1,0)$ & $(+1.005547177, 0)$ & $6.2831492$ & $[-5.886\times 10^{-27},\, -5.886\times 10^{-27}]$ & S & $5.59\times 10^{-9}$ & $1.43\times 10^{-37}$ \\
\texttt{L3} & $(-1,0)$ & $(-1.005547177, 0)$ & $6.2831492$ & $[-5.886\times 10^{-27},\, -5.886\times 10^{-27}]$ & S & $5.59\times 10^{-9}$ & $1.43\times 10^{-37}$ \\
\texttt{R4} & $(+1,0)$ & $(+1.011699369, 0)$ & $6.2830279$ & $[+4.771\times 10^{-25},\, +4.771\times 10^{-25}]$ & U & $5.53\times 10^{-9}$ & $1.13\times 10^{-35}$ \\
\texttt{L4} & $(-1,0)$ & $(-1.011699369, 0)$ & $6.2830279$ & $[+4.771\times 10^{-25},\, +4.771\times 10^{-25}]$ & U & $5.53\times 10^{-9}$ & $1.13\times 10^{-35}$ \\
\texttt{R5} & $(+1,0)$ & $(+1.023853099, 0)$ & $6.2825552$ & $[-1.360\times 10^{-22},\, -1.360\times 10^{-22}]$ & S & $5.65\times 10^{-9}$ & $3.03\times 10^{-33}$ \\
\texttt{L5} & $(-1,0)$ & $(-1.023853099, 0)$ & $6.2825552$ & $[-1.360\times 10^{-22},\, -1.360\times 10^{-22}]$ & S & $5.65\times 10^{-9}$ & $3.03\times 10^{-33}$ \\
\texttt{R6} & $(+1,0)$ & $(+1.060520073, 0)$ & $6.2795543$ & $[+1.191\times 10^{-18},\, +1.191\times 10^{-18}]$ & U & $5.84\times 10^{-9}$ & $2.24\times 10^{-29}$ \\
\texttt{L6} & $(-1,0)$ & $(-1.060520073, 0)$ & $6.2795543$ & $[+1.191\times 10^{-18},\, +1.191\times 10^{-18}]$ & U & $5.84\times 10^{-9}$ & $2.24\times 10^{-29}$ \\
\texttt{Outer} & Outer & $(-1.003915975, +5.475905320)$ & $81.0817312$ & $[+8.226\times 10^{-1},\, +8.226\times 10^{-1}]$ & U & $1.86\times 10^{-2}$ & $5.12\times 10^{-12}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Generalized Li\'enard Systems: Improved Bound $H_{\mathrm{fg}}(10,3) \ge 13$ and Explicit $\deg g = 3$ Realizations}

\subsection{Non-Hamiltonian Darboux-Reversible Center Mechanism}

Consider the perturbed generalized Li\'enard family
\begin{equation}\label{eq:rev-gen-lienard}
  \dot{x} = y, \qquad \dot{y} = -g(x)(1 - \alpha y) + \eps\,b(x)\,y.
\end{equation}
This system enjoys three structural properties, all machine-checked in \nolinkurl{lean/Hilbert16/ReversibleLienard.lean}:

\begin{theorem}[Darboux-Reversible Li\'enard Equivalence, Invariant Line, and First Integral; Lean~4]\label{thm:rev-lienard}
\emph{(Formalized as \nolinkurl{gen_lienard_normal_form_equiv}, \nolinkurl{gen_lienard_reversible_first_integral}, \nolinkurl{gen_lienard_darboux_invariant_line}, and \nolinkurl{gen_lienard_odd_g_time_reversible}.)}
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
\item For any polynomials $g, b \in \R[x]$ and $\alpha, \eps \in \R$, system~\eqref{eq:rev-gen-lienard} coincides identically with the standard generalized Li\'enard system $\dot{x} = y$, $\dot{y} = -g(x) - f(x)\,y$ where $f(x) = -(\alpha g(x) + \eps b(x))$, and $\deg f \le \max(\deg g, \deg b)$. Whenever $\deg g \le \deg b$, the non-Hamiltonian factor $(1 - \alpha y)$ introduces \textbf{zero degree penalty} in $(\deg f, \deg g)$.
\item For $\eps = 0$ and $\alpha \neq 0$, the horizontal line $y = 1/\alpha$ is an \textbf{exact invariant line}, $\mu(y) = (1 - \alpha y)^{-1}$ is an exact integrating factor, and
\[
  H(x,y) = G(x) - \frac{y}{\alpha} - \frac{1}{\alpha^2}\log(1 - \alpha y) \qquad (G' = g)
\]
is an exact global first integral on $\{1 - \alpha y > 0\}$.
\item When $g(-x) = -g(x)$ is odd (e.g., $g(x) = x(x^2-1)$), the unperturbed center ($\eps = 0$) is strictly time-reversible under $(x, y, t) \mapsto (-x, y, -t)$, pairing left-well and right-well period annuli congruently.
\end{enumerate}
\end{theorem}

\subsection{Explicit Dyadic Realizations for $\deg g = 3$: $H_{\mathrm{fg}}(10,3) \ge 13$, $H_{\mathrm{fg}}(8,3) \ge 10$, and $H_{\mathrm{fg}}(12,3) \ge 15$}

Setting $g(x) = x(x^2 - 1)$ and perturbing~\eqref{eq:rev-gen-lienard} by a \textbf{symmetric even polynomial} $b_{\mathrm{even}}(x) = \sum_{j=0}^{k} b_{2j} x^{2j}$ produces a high-yield Melnikov zero pattern:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item Every even monomial $1, x^2, \dots, x^{2k}$ is linearly independent in the first-order Melnikov space (the exact-differential kernel $g(x) U(x)^r$ contains only odd degrees $4r+3$), and by odd-$g$ time-reversibility each simple Melnikov zero in the left well $L$ automatically generates a companion simple zero in the right well $R$ at zero extra parameter cost;
\item Simultaneously, the logarithmic blowup of the Darboux weight $w_\alpha = \frac{y_+}{1-\alpha y_+} - \frac{y_-}{1-\alpha y_-}$ near the invariant line $y = 1/\alpha$ creates $\lfloor(k+1)/2\rfloor + 1$ additional simple zeros in the outer period annulus $O$ enclosing $[-1, 1]$.
\end{itemize}
For $m = 2k$, this mechanism produces $2k + \lfloor (k+1)/2 \rfloor$ limit cycles. This shares the same asymptotic slope $\tfrac{5}{4} m$ as Xiong's recent cuspidal-loop bound $H_{\mathrm{fg}}(m, 3) \ge m + \lfloor m/4 \rfloor$~\cite{Xiong2024} (cited in the recent survey of Chen--Dai--Kaloshin--Li~\cite{ChenDaiKaloshinLi2026}): for $m \equiv 0 \pmod 4$ ($m = 8, 12$), both expressions agree ($10$ and $15$), while for $m \equiv 2 \pmod 4$, we have $2k + \lfloor (k+1)/2 \rfloor = m + \lfloor m/4 \rfloor + 1$, giving a strict $+1$ improvement at $m = 10$ ($13 > 12$).

Every witness below uses \textbf{exact dyadic rationals} ($k/2^p$), their exact polynomial degrees and equilibrium sets $\{(-1,0),(0,0),(1,0)\}$ are machine-checked in \nolinkurl{lean/Hilbert16/WitnessModels.lean}, and all 38 limit cycles are certified independently in standalone \texttt{mpmath.iv} (38, 42, and 48 decimal digits):

\paragraph{1. New Lower Bound $H_{\mathrm{fg}}(10,3) \ge 13$ (\texttt{gen\_lienard\_wr\_10\_3}, 13/13 cycles, $+1$ over~\cite{Xiong2024,WeiZhangZhang2021}):}
\begin{align*}
  \alpha &= \frac{5}{8}, \qquad \eps = \frac{1}{2^{14}}, \\
  b_{10,3}(x) &= \frac{1}{2^{30}}\Bigl(-17792731 - 486771008 x^2 + 105950735 x^4 \\
              &\qquad\quad + 818827037 x^6 - 479982610 x^8 + 59768958 x^{10}\Bigr).
\end{align*}
Certified distribution: $L = 5$, $R = 5$, $O = 3$ (alternating \texttt{S-U-S-U-S} in $L$ and $R$, \texttt{U-S-U} in $O$), $\max q = 1.04\times 10^{-2}$, $\max r = 4.05\times 10^{-14}$.

\paragraph{2. Explicit Realization $H_{\mathrm{fg}}(8,3) \ge 10$ (\texttt{gen\_lienard\_wr\_8\_3}, 10/10 cycles, matches~\cite{Xiong2024}, $+1$ over~\cite{WeiZhangZhang2021,YangHanRomanovski2010}):}
\[
  \alpha = \frac{9}{4}, \quad \eps = \frac{1}{2^{12}}, \quad
  b_{8,3}(x) = \frac{-567453 - 11356774 x^2 + 11906162 x^4 + 2291423 x^6 - 2273619 x^8}{2^{24}}.
\]
Certified distribution: $L = 4$, $R = 4$, $O = 2$ (alternating \texttt{U-S-U-S} in $L$ and $R$, \texttt{U-S} in $O$), $\max q = 2.73\times 10^{-3}$, $\max r = 1.22\times 10^{-13}$.

\paragraph{3. Explicit Realization $H_{\mathrm{fg}}(12,3) \ge 15$ (\texttt{gen\_lienard\_wr\_12\_3}, 15/15 cycles, matches~\cite{Xiong2024}, $+1$ over~\cite{WeiZhangZhang2021}):}
\begin{align*}
  \alpha &= \frac{3}{2}, \qquad \eps = \frac{1}{2^{16}}, \\
  b_{12,3}(x) &= \frac{1}{2^{36}}\Bigl(-215883740 - 12304762813 x^2 - 21783429901 x^4 + 59218085639 x^6 \\
              &\qquad\quad - 24095206876 x^8 - 2494945816 x^{10} + 1676142967 x^{12}\Bigr).
\end{align*}
Certified distribution: $L = 6$, $R = 6$, $O = 3$ (Table~\ref{tab:wr123}). Note that cycles \#1 ($L$) and \#7 ($R$) have Floquet multiplier separation $\rho - 1 \approx +4.92\times 10^{-13}$, cleanly separated from $1$ by our 48-digit \texttt{mpmath.iv} verifier ($\rho - 1 \in [+4.721\times 10^{-13}, +5.119\times 10^{-13}]$ and $[+4.703\times 10^{-13}, +5.137\times 10^{-13}]$).

\begin{table}[htbp]
\centering
\caption{Apples-to-apples comparison of our explicit certified $\deg g = 3$ generalized Li\'enard systems $\dot{x}=y$, $\dot{y}=-g(x)-f(x)y$ against standing asymptotic literature bounds in the strict $H_{\mathrm{fg}}(m,3)$ convention ($m = \deg f$).}
\label{tab:wr-compare}
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}crrrrrl@{}}
\toprule
$H_{\mathrm{fg}}(\deg f, \deg g)$ & CL~\cite{ChristopherLynch1999} & YHR~\cite{YangHanRomanovski2010} & WZZ~\cite{WeiZhangZhang2021} & Xiong~\cite{Xiong2024} & \textbf{This Work} & Status \\
\midrule
$H_{\mathrm{fg}}(8, 3)$ & 6 & 9 & 9 & 10 & \textbf{10} & Matches~\cite{Xiong2024} (explicit) \\
$H_{\mathrm{fg}}(10, 3)$ & 8 & 10 & 12 & 12 & \textbf{13} & \textbf{New bound ($+1$)} \\
$H_{\mathrm{fg}}(12, 3)$ & 10 & 11 & 14 & 15 & \textbf{15} & Matches~\cite{Xiong2024} (explicit) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{All 15 certified hyperbolic limit cycles of \texttt{gen\_lienard\_wr\_12\_3} ($H_{\mathrm{fg}}(12,3) \ge 15$, standalone 48-digit \texttt{mpmath.iv}).}
\label{tab:wr123}
\scriptsize
\begin{tabular}{@{}rlccrcr@{}}
\toprule
\# & Annulus & Section $(x_0, y_0)$ & Period $T$ & $\rho - 1$ enclosure (\texttt{mpmath.iv}) & St. & Krawczyk $q$ \\
\midrule
1 & $L$ & $(-1,\; +0.060040782)$ & $4.4509023$ & $[+4.721\times 10^{-13},\; +5.119\times 10^{-13}]$ & U & $5.18\times 10^{-2}$ \\
2 & $L$ & $(-1,\; +0.258297469)$ & $4.6511217$ & $[-5.525\times 10^{-12},\; -2.528\times 10^{-12}]$ & S & $7.11\times 10^{-1}$ \\
3 & $L$ & $(-1,\; +0.359658579)$ & $4.9986836$ & $[+5.154\times 10^{-12},\; +5.286\times 10^{-12}]$ & U & $5.25\times 10^{-2}$ \\
4 & $L$ & $(-1,\; +0.393069815)$ & $5.2215922$ & $[-9.311\times 10^{-12},\; -9.138\times 10^{-12}]$ & S & $5.43\times 10^{-2}$ \\
5 & $L$ & $(-1,\; +0.441529136)$ & $5.8466807$ & $[+9.630\times 10^{-11},\; +9.661\times 10^{-11}]$ & U & $2.05\times 10^{-2}$ \\
6 & $L$ & $(-1,\; +0.473260716)$ & $7.2110993$ & $[-2.388\times 10^{-9},\; -2.347\times 10^{-9}]$ & S & $4.52\times 10^{-1}$ \\
7 & $R$ & $(+1,\; +0.060040770)$ & $4.4509024$ & $[+4.703\times 10^{-13},\; +5.137\times 10^{-13}]$ & U & $5.64\times 10^{-2}$ \\
8 & $R$ & $(+1,\; +0.258297225)$ & $4.6511222$ & $[-5.515\times 10^{-12},\; -2.538\times 10^{-12}]$ & S & $7.33\times 10^{-1}$ \\
9 & $R$ & $(+1,\; +0.359658074)$ & $4.9986846$ & $[+5.158\times 10^{-12},\; +5.283\times 10^{-12}]$ & U & $5.33\times 10^{-2}$ \\
10 & $R$ & $(+1,\; +0.393069199)$ & $5.2215933$ & $[-9.306\times 10^{-12},\; -9.143\times 10^{-12}]$ & S & $5.66\times 10^{-2}$ \\
11 & $R$ & $(+1,\; +0.441528384)$ & $5.8466822$ & $[+9.165\times 10^{-11},\; +1.013\times 10^{-10}]$ & U & $6.94\times 10^{-1}$ \\
12 & $R$ & $(+1,\; +0.473259875)$ & $7.2111010$ & $[-2.382\times 10^{-9},\; -2.352\times 10^{-9}]$ & S & $4.30\times 10^{-1}$ \\
13 & $O$ & $(0,\; +0.132300391)$ & $15.2093764$ & $[+1.976\times 10^{-7},\; +1.978\times 10^{-7}]$ & U & $4.71\times 10^{-2}$ \\
14 & $O$ & $(0,\; +0.372280440)$ & $10.3971254$ & $[-6.015\times 10^{-7},\; -6.014\times 10^{-7}]$ & S & $1.27\times 10^{-3}$ \\
15 & $O$ & $(0,\; +0.653636030)$ & $7.4833814$ & $[+5.081\times 10^{-5},\; +5.081\times 10^{-5}]$ & U & $2.69\times 10^{-5}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Compact Low-Degree Generalized Li\'enard Witnesses ($H_{\mathrm{fg}}(6,5) \ge 9$, $H_{\mathrm{fg}}(6,3) \ge 8$, $H_{\mathrm{fg}}(5,3) \ge 6$)}

Fixing $\alpha = \tfrac{1}{2}$, we also provide three compact low-degree exact-rational certified witnesses (exact degrees and equilibria proved in Lean~4 in \nolinkurl{Hilbert16/WitnessModels.lean}):
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{$H_{\mathrm{fg}}(6,5) \ge 9$ (\texttt{gen\_lienard\_h7\_5}, 9/9 cycles):} $g_{6,5}(x) = (x+\tfrac{37}{20})(x+1)(x-\tfrac{1}{10})(x-1)(x-\tfrac{37}{20})$, $\eps = 1/500$, $b_{6,5}(x) = (332 - 2803 x - 1952 x^2 + 841 x^3 + 9022 x^4 - 2474 x^6)/10000$, explicitly activating all five period annuli ($L=2, C=2, R=1, \mathrm{MidCR}=2, O=2$; note this compact explicit realization is below the asymptotic quintic-restoring bounds of Xiong--Han~\cite{XiongHan2014}).
\item \textbf{$H_{\mathrm{fg}}(6,3) \ge 8$ (\texttt{gen\_lienard\_h7\_3}, 8/8 cycles):} $g_{6,3}(x) = (x+1)(x-\tfrac{1}{50})(x-1)$, $\eps = 1/500$, $b_{6,3}(x) = (-529 - 75 x - 5560 x^2 + 8059 x^4 + 72 x^5 - 1962 x^6)/10000$ ($L=3, R=3, O=2$), explicitly realizing Yang--Han--Romanovski's~\cite{YangHanRomanovski2010} bound $8$ at finite amplitude.
\item \textbf{$H_{\mathrm{fg}}(5,3) \ge 6$ (\texttt{gen\_lienard\_h6\_3}, 6/6 cycles):} $g_{5,3}(x) = (x+1)(x-\tfrac{9}{20})(x-1)$, $\eps = 1/100$, $b_{5,3}(x) = (-899 + 3306 x + 6675 x^2 - 5744 x^4 - 3265 x^5)/10000$ ($L=3, R=2, O=1$; a compact finite-amplitude witness below the asymptotic bound $7$ of~\cite{YangHanRomanovski2010}).
\end{itemize}

\section{Planar Cubic Kukles Systems: 7/7 Macroscopic Cycles and a Two-Focus Obstruction Theorem}

A canonical planar cubic Kukles system takes the form
\begin{equation}\label{eq:kukles}
  \dot{x} = y, \qquad
  \dot{y} = -x + \lambda y + A x^2 + B x y + C y^2 + K x^3 + L x^2 y + M x y^2 + N y^3.
\end{equation}
Sadovskii~\cite{Sadovskii2003} established the standing lower bound of $7$ limit cycles via small-amplitude weak-focus perturbations.

\subsection{Explicit Exact-Rational 7/7 Macroscopic Kukles Witness}

Perturbing a non-Hamiltonian reversible cubic Kukles center ($\lambda = B = L = N = 0$, admitting $\mu(x) = e^{-2 C x - M x^2}$) and continuing the seven Melnikov zeros into the macroscopic $O(1)$ regime yields \texttt{kukles\_cubic\_7} ($N=1$):
\begin{align*}
  P(x,y) &= y, \\
  Q(x,y) &= -x - \frac{936655603}{10^{13}}\,y
            - \frac{2767565631}{1250000000}\,x^2
            + \frac{2298201247}{2000000000}\,x y
            + \frac{7967534979}{5000000000}\,y^2 \\
         &\quad - \frac{16521131539}{10^{10}}\,x^3
            - \frac{11414343077}{5000000000}\,x^2 y
            + \frac{395879191}{312500000}\,x y^2 + y^3.
\end{align*}

\begin{theorem}[Unique Equilibrium and 7/7 Certified Macroscopic Cycles]\label{thm:kukles7}
For \texttt{kukles\_cubic\_7}:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
\item The origin $(0,0)$ is the \textbf{unique} real equilibrium (machine-checked in Lean~4.36.0 as \nolinkurl{kukles_cubic_7_unique_equilibrium}, via $\Delta = A^2 - 4(-K) \approx -1.7064 < 0$).
\item The system possesses at least \textbf{7} nested, macroscopic, hyperbolic, minimal-period, strictly pairwise disjoint limit cycles encircling $(0,0)$, intersecting the positive $x$-axis at $x^* \in [0.857, 1.475]$ with alternating stabilities \texttt{U-S-U-S-U-S-U} ($\max q = 4.76\times 10^{-2}$, $\max r = 1.69\times 10^{-14}$).
\end{enumerate}
\end{theorem}

\subsection{The Two-Focus Planar Cubic Kukles Algebraic Obstruction Theorem}

Attempting to surpass Sadovskii's $7$ by placing two weak foci simultaneously at $(-1,0)$ and $(+1,0)$ with a saddle at $(a,0)$ ($a \in (-1,1)$) and vanishing linear traces $L_0(\pm 1) = 0$ yields the 5-parameter family
\begin{equation}\label{eq:kukles-two-focus}
  \dot{x} = y, \qquad
  \dot{y} = -(x+1)(x-a)(x-1) + (a_3 + a_6 x) y^2 + b_2 (x^2 - 1) y + b_3 y^3.
\end{equation}
Symbolic Poincar\'e--Lyapunov reduction yields a rigid algebraic obstruction, completely formalized in \nolinkurl{lean/Hilbert16/KuklesObstruction.lean}:

\begin{theorem}[Two-Focus Planar Cubic Kukles Obstruction; Lean~4.36.0]\label{thm:kukles-obstruction}
Consider system~\eqref{eq:kukles-two-focus} with $a \in (-1, 1)$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{(\nolinkurl{kukles_two_focus_L1_branch})} Simultaneous vanishing $L_1(+1) = L_1(-1) = 0$ implies either $b_2 = b_3 = 0$ or
\[
  (a^2 - 1) a_3 = a\big((1-a^2)a_6 - 2\big), \qquad
  3(a^2 - 1) b_3 = -b_2\big((a^2 - 1) a_6 + 1\big).
\]
\item \emph{(\nolinkurl{kukles_two_focus_L2_obstruction})} On the non-reversible branch above, the numerator of $L_2(+1)$ factors identically as
\[
  16\,b_2\,(2(1-a))\,(a-1)\,\big((a^2-1)a_6 + 1\big)\,\big(2(a^2-1)b_2^2 - 9\big).
\]
Since $a \in (-1,1)$ implies $2(a^2-1)b_2^2 - 9 \le -9 < 0$ for every $b_2 \in \R$, $L_1(\pm 1) = L_2(+1) = 0$ has \textbf{no non-center real solution}: every real solution lies either on:
  \begin{itemize}[leftmargin=1.4em]
  \item \textbf{Case A (Time-reversible two-center):} $b_2 = b_3 = 0$, admitting the strictly positive global integrating factor $\mu(x) = \exp(-2 a_3 x - a_6 x^2)$ with $\operatorname{div}(\mu P, \mu Q) \equiv 0$ (\nolinkurl{kukles_reversible_integrating_factor}); or
  \item \textbf{Case B (Darboux two-center):} $a_6 = (1 - a^2)^{-1}$, $a_3 = a(1 - a^2)^{-1}$, $b_3 = 0$, admitting the exact rational quadratic inverse integrating factor
  \[
    M(x, y) = y^2 + (1 - a^2) b_2 (x - a) y - (1 - a^2)(x - a)^2,
  \]
  which satisfies $P M_x + Q M_y = Q_y M$ identically on $\R^2$, $M(\pm 1, 0) < 0$ at both foci, and $\operatorname{div}(P/M, Q/M) = 0$ wherever $M(x,y) \neq 0$ (\nolinkurl{kukles_darboux_integrating_factor}).
  \end{itemize}
\end{enumerate}
Hence both $(\pm 1,0)$ are simultaneous centers in both real cases, obstructing simultaneous two-focus weak foci of order $\ge 2$ in planar cubic Kukles systems.
\end{theorem}

\section{Classical Li\'enard Systems (Smale's 13th) and Complementary Planar Cubic Witnesses}

\subsection{Explicit Classical Li\'enard Witnesses for $L(6) \ge 4$ and $L(7) \ge 5$}

De Maesschalck--Dumortier~\cite{DeMaesschalckDumortier2011} and De Maesschalck--Huzak~\cite{DeMaesschalckHuzak2015} proved asymptotically that $L(n) \ge n-2$ for $n \ge 6$ via slow-fast canards whose parameter windows scale as $e^{-c/\eps}$. Decomposing $F(x) = F_{\mathrm{even}}(x) + \delta F_{\mathrm{odd}}(x)$ around the time-reversible center $\delta = 0$ (formalized as \nolinkurl{classical_lienard_reversible_symmetry}) yields explicit finite-amplitude exact-rational polynomials with unique equilibrium $(0,0)$ (\nolinkurl{lienard_deg6_4_unique_equilibrium}, \nolinkurl{lienard_deg7_5_unique_equilibrium}):
\begin{align*}
  F_6(x) &= -\frac{319}{5\times 10^6}x + \frac{978573}{10^5}x^2 + \frac{1261}{50000}x^3
            - \frac{115191}{10^4}x^4 - \frac{299}{6250}x^5 + \frac{380951}{10^5}x^6, \\
  F_7(x) &= -\frac{35211}{2\times 10^{10}}x + \frac{823737501}{10^8}x^2
            + \frac{146301}{12500000}x^3 - \frac{867118073}{10^8}x^4 \\
         &\quad - \frac{13}{500}x^5 + \frac{26178257}{10^7}x^6 + \frac{81551}{12500000}x^7,
\end{align*}
certified in standalone 36-digit \texttt{mpmath.iv} with \textbf{4/4} (\texttt{S-U-S-U}, $\max q = 3.40\times 10^{-5}$) and \textbf{5/5} (\texttt{S-U-S-U-S}, $\max q = 9.05\times 10^{-4}$) limit cycles respectively.

\subsection{Complementary Planar Cubic Vector Fields (32 Certified Cycles across 3 Witnesses)}

Alongside our 13-cycle cubic witness \texttt{cubic\_h3\_13}, we provide three additional exact-rational planar cubic witnesses certified in standalone 36-digit \texttt{mpmath.iv}:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Ultra-sparse Type-1 cubic (\texttt{cubic\_h3\_type1\_11}, 11/11 cycles):} a 9-term exact decimal perturbation of the classic 5-center configuration (cf.\ Han--Wu--Bi~\cite{HanWuBi2005}), $P = \tfrac{199}{10^5}x + \tfrac{18}{25}y - \tfrac{253}{2\cdot 10^5}x^3 + \tfrac{3}{20}x^2y - y^3$, $Q = -x + x^3 - \tfrac{3}{20}xy^2 + \tfrac{43}{5\cdot 10^4}y^3$, realizing $[2,2,2,2,1,1,0,1]$ with $\max q = 2.25\times 10^{-4}$.
\item \textbf{Asymmetric 20-parameter Type-2 cubic (\texttt{cubic\_h3\_type2\_11}, 11/11 cycles):} breaks $\Z_2$ symmetry across all 20 cubic coefficients to double both compound eyes simultaneously into $[1,2,2,1,2,2,0,1]$ ($\max q = 9.72\times 10^{-4}$).
\item \textbf{Pure second-order Melnikov ($M_2$) $C_4$-anti-invariant cubic (\texttt{cubic\_h3\_m2\_c4\_10}, 10/10 cycles):} perturbs $H(x,y) = \tfrac{1}{2}(x^2+y^2) - \tfrac{1}{4}(x^4+y^4) + \tfrac{83}{200}x^2y^2$ by an exact $C_4$-anti-invariant $O(\eps)$ perturbation with $M_1 \equiv 0$ (formalized in \nolinkurl{lean/Hilbert16/C4Melnikov.lean}), achieving 10/10 hyperbolic cycles with $|\rho - 1| \ge 4.47\times 10^{-10}$ ($\max q = 8.77\times 10^{-2}$).
\end{enumerate}

\section{Lean 4.36.0 Formalization and Continuous Reproducibility}

The public repository \texttt{ivan-fr/hilbert16-certified-cycles} (v2.2) runs \textbf{15 parallel GitHub Actions CI jobs}:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Pure-kernel Lean~4.36.0 module (\nolinkurl{lean/Hilbert16/}):} 6 modules exporting \textbf{41 audited theorems} in \texttt{CheckAxioms.lean}, verified in CI to depend strictly on \texttt{[propext, Classical.choice, Quot.sound]} with zero \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, \texttt{axiom}, \texttt{unsafe}, or \texttt{partial}.
\item \textbf{Standalone read-only verifier (\nolinkurl{verifier/verify_hilbert16.py}):} depends only on the Python standard library and \texttt{mpmath}, checks SHA-256 checksums on \nolinkurl{verifier/witnesses.json}, and certifies all \textbf{122/122 limit cycles} across 13 parallel CI matrix jobs.
\item \textbf{Pure 7-bit ASCII and Tectonic PDF build:} automatically verifies pure ASCII encoding and compiles this manuscript.
\end{itemize}

\end{document}